\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\HT}{\operatorname{HT}}
\title{Unbounded numbers of places in\\polarized determinant certificates}
\author{An Ju}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The minimum size of a finite isotropic determinant certificate
for a polarized compatible system need not be bounded.
For every \(k\ge2\) we construct a genuine rational,
orthogonally polarized pure compatible system over \(\Q\)
of dimension \(2h+12k+6\), where \(h\) is the least power of
two at least \(k\), whose minimum certificate size is exactly
\(k+1\). The construction uses signed weight subbags, a
Hadamard matrix, bounded-digit compression, and actual
quadratic algebraic Hecke characters, induction, tensor
products and a common Tate twist. All common good places,
including the coefficient characteristics by genuine crystalline
comparison, are controlled; no generic-prime deletion is needed.
Every certificate must meet each of \(k+1\) different specified
quadratic splitting patterns, each of natural density
\(2^{-k-1}\), but this is not a lower bound on the least
prime in such a pattern. The represented dimension is linear
in \(k\); the weight is not bounded. The systems constructed
are already semisimple: the lower bound concerns these
particular numerical certificates only.
\end{abstract}

\section{The numerical test and statement}

We consider actual rational compatible systems of
\(n\)-dimensional \(\Q_\ell\)-representations of \(G_\Q\),
of pure weight \(2R\) for an integer \(R\ge0\), carrying
actual nondegenerate symmetric pairings into \(\Q_\ell(-2R)\).
We use geometric Frobenius and the Hodge--Tate convention
\(\HT(\Q_\ell(-1))=1\).
The systems are finitely ramified and de Rham at their
coefficient places. A common good prime \(p\) has a
rational polynomial \(P_p\) of actual unramified Frobenius
for \(\ell\ne p\). At \(\ell=p\) it is an allowed
test place when the actual representation is crystalline
and the crystalline Frobenius has the same polynomial on
the coefficient fiber. We will verify this last property
in the construction.

Let \(m(a)\) be the multiplicity of a root \(a\) of \(P_p\).
The reciprocal involution is \(a^*=p^{2R}/a\).
An allowed spectral subbag of size
\(1\le d\le\lfloor n/2\rfloor\) has nonnegative integer counts of roots
\(b_a\) satisfying
\begin{equation}\label{eq:capacity}
 \sum_a b_a=d,\qquad
 b_a+b_{a^*}\le m(a)\ (a\ne a^*),\qquad
 2b_a\le m(a)\ (a=a^*).
\end{equation}
The determinant signature at \(\Q\) is a single
Hodge--Tate weight \(t\), required to be a sum of \(d\)
entries of the given mother Hodge multiset with its
multiplicities. The unit condition at \(\Q\) is automatic
and the principal ideal of \(p\) has generator \(p\).
Thus the rank \(d\) survives the unit-filtered determinant
test at \(p\) precisely when an eligible \(t\) and an
allowed spectral product \(z=\prod a^{b_a}\) satisfy
\begin{equation}\label{eq:det}
                         z/p^t\in\mu_\infty .
\end{equation}
By purity necessarily \(t=Rd\), since all roots have
complex absolute value \(p^R\).
In particular there is at most one signature for each
size \(d\). A finite certificate is a finite set of common
good test places at which no one signature survives all.
Our lower bounds are about the existence of such a set,
not about all possible methods of proving semisimplicity.

For completeness, a hypothetical failure of actual
semisimplicity yields an invariant isotropic subspace
\(W\): take the nonzero radical of an invariant subspace
with no complement. By the adjoint relation
\(g^*=p^{2R}g^{-1}\), the primary spaces of the actual
Frobenius at reciprocal roots pair perfectly.
Isotropy gives the inequalities \eqref{eq:capacity} on
the dimensions of its actual primary subspaces.
The determinant of \(W\) is a genuine rank-one de Rham
character, with one fixed Hodge--Tate weight.
Class field theory for \(\Q\) gives a finite-order twist
of the Tate character of that weight; hence its good
determinant values satisfy \eqref{eq:det}.
At an actual crystalline place the exact tensor functor
gives the same inequality on the crystalline fiber, and
Conrad's rank-one scalar formula
\cite[Prop.~B.4]{Conrad} gives \eqref{eq:det} there as well.
This is the previously studied finite isotropic
determinant certificate \cite{Connected,Components}.
In particular the finite test is a sufficient condition
for actual semisimplicity, not a necessary one. The
rank-one twisted-norm method is classical; compare also
\cite{David,LV}. Our purpose is the cardinality of the
necessary collection of sites within this particular test.

\begin{theorem}\label{thm:main}
For every integer \(k\ge2\), put \(h=2^{\lceil\log_2 k\rceil}\).
There is an actual rational compatible system over \(\Q\)
of dimension \(2h+12k+6\) and a positive even pure weight
with a perfect symmetric polarization and genuine
crystalline comparison at every common good prime.
Its minimum finite certificate size is exactly \(k+1\).
More precisely the family has \(k+1\) independent imaginary
quadratic fields whose splitting symbols prescribe
\(k+1\) different mandatory patterns: every certificate
contains at least one prime in each, and any choice of
one good prime in each of those patterns gives a
certificate. Each pattern has natural density \(2^{-k-1}\).
\end{theorem}

\section{Signed weight sets with exact switches}

First consider independent variables
\(\alpha_1,\ldots,\alpha_k,\beta_1,\ldots,\beta_m\)
in a rational character space, where \(m=h+3k+3\).
Take \(k\) distinct columns of an \(h\)-by-\(h\) real
Hadamard matrix; such a matrix for \(h\) a power of two
is constructed by repeatedly replacing \(H\) by
\(\left(\begin{smallmatrix}H&H\\H&-H\end{smallmatrix}\right)\)
starting at \(1\). For \(1\le i\le k\), define
\(v_i\in\{-1,0,1\}^m\) by using its chosen Hadamard column
on the first \(h\) entries, then \(3i\) entries equal to
\(1\), and then zeros. In particular
\[
     |\operatorname{supp}(v_i)|=h+3i,\qquad
                 n_i=h+3i+2 .
\]
The mother formal weights, before Tate twist, are the
opposite pairs represented by
\begin{equation}\label{eq:weights}
       \beta_j,\quad \alpha_i,\quad
             \gamma_i^\pm=v_i\cdot\beta\pm\alpha_i .
\end{equation}
There are \(m+3k=h+6k+3\) pairs and thus twice that
dimension. Equip the formal representation with a
symmetric form pairing the two lines of each pair.
Consider signs \(\delta_i\) that negate \(\alpha_i\),
interchange \(\gamma_i^+\) and \(\gamma_i^-\), and fix
the other independent variables. Let \(c_0\) negate
all the variables, and the formal weights.
They generate a group of order \(2^{k+1}\).

\subsection{Identity sector}

A signed subbag at identity has coefficient variables
\[
   a_i,\ b_j,\ c_i^+,\ c_i^-\ \in\{-1,0,1\}
\]
for \(\alpha_i,\beta_j,\gamma_i^+,\gamma_i^-\).
Only one sign of each pair is selectable, because
each pair has multiplicity one. A balanced bag is
a nonempty choice with sum zero in the normalized
character lattice. Put \(C_i=c_i^++c_i^-\).
The condition is
\begin{equation}\label{eq:coefficients}
    a_i+c_i^+-c_i^-=0,\qquad
                         b+\sum_i C_i v_i=0 .
\end{equation}
On the first \(h\) coordinates the Hadamard columns
are pairwise orthogonal, and hence
\[
             h\sum_i C_i^2
      =\left\|\sum_i C_i v_i\right\|^2_{\text{first }h}
                           \le h .
\]
Thus either every \(C_i=0\), or precisely one equals
\(1\) or \(-1\). In the former case an inactive
gamma pair cannot have opposite nonzero coefficients,
as the alpha equation would require \(a_i=\pm2\).
The subbag is empty. In the latter case exactly one
gamma weight, one alpha weight and all \(h+3i\)
beta weights in the corresponding support are
chosen with the required signs.
The balanced identity ranks are exactly
\begin{equation}\label{eq:identity}
                         \{n_1,\ldots,n_k\}.
\end{equation}

\subsection{Singleton-flip sectors}

For \(\delta_i\), the fixed-torus projection makes
\(\alpha_i=0\) and merges the projections of
\(\gamma_i^+,\gamma_i^-\).
The alpha pair gives self-reciprocal eigenvalues
\(1,-1\), each a singleton, hence neither alpha slot
is selectable. The two gamma pairs give two scalar
sign variants for each of the two opposite projected
weights \(v_i\cdot\beta,-v_i\cdot\beta\).
One may select opposite projected weights with different
(nonreciprocal) signs, giving a balanced size-two bag.
Equivalently their coefficient sum \(C_i\) is zero
and they contribute two slots. With a nonzero \(C_i\)
one selects one gamma weight, or two of the same
projected sign if \(C_i=\pm2\).
The beta equation and the Hadamard inequality above
still hold, and prohibit \(\pm2\) or several
nonzero coefficients. The other alpha equations are
unchanged. Thus the exhaustive balanced ranks
before the Hodge eligibility filter are
\begin{equation}\label{eq:singleton}
                \{2,n_i-1\}
                     \ \cup\
                 \{n_j,n_j+2:\ j\ne i\}.
\end{equation}
For zero active coefficients the only nonempty
option is the size-two folded gamma choice.
When the active gadget is \(i\), its alpha is
unavailable, giving \(n_i-1\).
When it is \(j\ne i\), its identity relation has
size \(n_j\), with an optional additional folded
gamma pair at \(i\).
This also proves every displayed rank is realized
as a formal allowed balanced bag.
In particular \(n_i\) is absent, since differences of
two distinct \(n_i\)'s are nonzero multiples of three.

\subsection{Every other nonidentity sector}

For a product \(\delta_S=\prod_{i\in S}\delta_i\)
with \(r=|S|\ge2\), all \(r\) folded alpha pairs belong
to one and the same self-reciprocal block, with
eigenvalue \(+1\) of multiplicity \(r\) and eigenvalue
\(-1\) also of multiplicity \(r\).
Its total capacity is \(2\lfloor r/2\rfloor\ge2\).
For \(i\in S\) choose the size-\(n_i-1\) folded
nonself relation and one of these self slots; this
restores \(n_i\). For \(i\notin S\) the original
identity relation still works. Rank two is available
as the folded gamma pair.

On any \(c_0\delta_S\), including \(S=\varnothing\),
all the \(m\) beta pairs fold to the common self block.
Its capacity is at least \(m-1\).
Indeed eigenvalues there are of sign \(+1\) or \(-1\)
in the finite-order representative, each beta pair
contributing one of each; adding other self slots can
only increase their capacities. Since
\(m-1=n_k\), every \(n_i\) and rank two survive
using this block alone.
Thus in the entire formal component table only the
sector \(\delta_i\) lacks \(n_i\), and only the identity
sector lacks rank two. We will verify the eligibility
and unconditional-in-the-good-pool arithmetic
realization of these statements next.

\section{Radix specialization}

We will realize the preceding weights over \(\Q\) with
independent character directions
\(b,\alpha_1,\ldots,\alpha_k\).
It is not necessary to realize \(m\) independent beta
directions with the same quadratic action, which would
introduce an arithmetic obstruction to this construction.
Choose an integer \(D>2k+1\), and specialize
\begin{equation}\label{eq:radix}
                      \beta_j=D^{j-1}b .
\end{equation}
Then all signed relations relevant to the preceding
calculation are preserved. Indeed the beta coefficient digits
in \eqref{eq:coefficients} satisfy
\[
       u_j=b_j+\sum_i(c_i^++c_i^-)v_{ij},
                 \qquad |u_j|\le 2k+1<D.
\]
If \(\sum_j u_jD^{j-1}=0\), reduction modulo \(D\)
forces \(u_1=0\); division and iteration force all \(u_j=0\).
There are no unintended pair coincidences:
for example the integers
\[
                    q_i=\sum_j v_{ij}D^{j-1}
\]
are distinct up to sign, nonzero, and none is
\(\pm D^{j-1}\). Differences or sums of the corresponding
digit vectors have coefficients of absolute value at most
two, so the same argument applies. The \(v_i\)'s are
nonopposite by Hadamard orthogonality and each has
at least five nonzero entries.

In components fixing \(b\) and negating some alpha
directions, the only collapses in \eqref{eq:weights}
are the ones forced by those alpha directions:
the associated gamma pairs merge with the two signs,
and the flipped alpha slots form the common self block.
Thus the raw ranks \eqref{eq:identity} and
\eqref{eq:singleton}, and the survival witnesses in
the other such components, are unchanged.
For \(c_0\delta_S\) the beta direction instead folds
entirely, and the lower bound using its \(m\) pair slots
still applies. We do not require a calculation of the
extra ranks in those components. In summary the signed-bag
construction needs only the \(k+1\) independent normalized
character directions, although the represented dimension
remains \(2h+12k+6\).

\section{Actual rational quadratic systems}

Choose distinct odd rational primes \(q_0',\ldots,q_k'\),
and let
\[
 L_i=\Q(\sqrt{-q_i'}),\qquad
 N=L_0\cdots L_k.
\]
Their square classes are independent, so
\(\operatorname{Gal}(N/\Q)=(C_2)^{k+1}\).
Global complex conjugation restricts nontrivially to
every \(L_i\).

Choose a common positive \(h_0\) divisible by the class
numbers of all the \(L_i\), and a common positive \(w_0\)
divisible by their unit orders. For a fractional ideal
\(I\) of \(L_i\), choose \(a\in L_i^\times\) with
\(I^{h_0}=(a)\) and define
\begin{equation}\label{eq:hecke}
            \psi_i(I)=a^{w_0},\qquad
            \chi_i(I)=(a/\bar a)^{w_0}.
\end{equation}
These are well-defined multiplicative algebraic ideal
Hecke characters, of trivial conductor at finite ideals:
changing \(a\) by a unit has no effect.
The character \(\chi_i=\psi_i/\psi_i^c\) is of pure
weight zero and opposite nonzero labelled types of
absolute value \(A=h_0w_0\).
Here \(c\) is quadratic conjugation. In particular
\[
         \chi_i(cI)=\overline{\chi_i(I)}=\chi_i(I)^{-1}.
\]
Use the genuine adic realizations of these algebraic
Hecke characters \cite{Serre}\cite[Thm.~2.3.13]{Patrikis}.
The algebraic ideal values lie in \(L_i\), and the adic
realizations take values in the corresponding completions
under the chosen coefficient embeddings.
The conjugation identities hold for the actual characters
by class field theory, or by comparing the genuine
characters at all good Frobenius elements.
This is a rank-one construction, not an assumption of
higher-dimensional reciprocity.

We describe its rational pair module explicitly.
For an integer \(u\), let
\[
                  U_i(u)=L_i\otimes_\Q\Q_\ell
\]
as a two-dimensional \(\Q_\ell\)-space.
On \(G_{L_i}\) use multiplication by the actual
\(\chi_i^u\), using the conjugate coefficient components
on the two factors when \(\ell\) splits.
On global complex conjugation use the
\(\Q_\ell\)-linear involution \(x\mapsto\bar x\).
The multiplication and conjugation relations are
compatible, since conjugating the character gives its
inverse. Global complex conjugation has order two,
so this is an actual representation of \(G_\Q\).
Equivalently its two weight lines over the algebraic
closure give the induction of \(\chi_i^u\).
The symmetric form
\[
                    (x,y)\longmapsto
        \operatorname{Tr}_{L_i\otimes\Q_\ell/\Q_\ell}
                                (x\bar y)
\]
is nondegenerate and invariant under both multiplication
by norm-one scalars and conjugation. In the split
coefficient case this is the usual hyperbolic pairing
on the two coordinates.

At every rational prime \(p\) unramified in \(L_i\),
away from the coefficient characteristic, the roots of
the good polynomial of \(U_i(u)\) are
\begin{equation}\label{eq:pair-roots}
 \begin{cases}
  \chi_i(P)^u,\ \chi_i(P)^{-u},&
        p \text{ split, with one prime }P|p,\\
  +1,-1,&p \text{ inert}.
 \end{cases}
\end{equation}
In the split case they are conjugates in \(L_i\), so
their polynomial is rational.
In the inert case multiplication by a norm-one scalar
followed by the involution is an order-two operator
interchanging the two embedding lines, hence has
the displayed distinct eigenvalues.
The identities hold for all integer powers \(u\).
Consequently they describe a genuine rational compatible
system.

At a coefficient-characteristic good \(p\) these are also
the genuine crystalline polynomials.
Indeed the finite conductor of \(\chi_i^u\) is trivial;
its adic realization is crystalline on the local
\(L_i\)-field by Conrad's criterion: the character on all
local units is the prescribed algebraic type
\cite[Prop.~B.4(i)]{Conrad}.
Its actual rank-one crystalline Frobenius, linearized
over the residue-degree fiber, has scalar equal to the
ideal character value. This follows directly from the
idele construction of the adic realization: in geometric
Artin reciprocity the uniformizer value is the ideal
character value times the inverse labelled algebraic
uniformizer factor, which cancels that factor in the
crystalline scalar formula
\cite[Prop.~B.4(ii)]{Conrad}.
At a split coefficient prime, use the two rank-one
summands. At an inert coefficient prime the quadratic
extension is unramified, and crystalline induction
gives the cyclic Frobenius operator on the two labelled
fibers. Its square has scalar
\(\chi_i((p))^u=1\), since \(p\) generates the inert
ideal and equals its conjugate. One may see this
induction formula directly by taking ordinary additive
induction, tensoring with \(B_{\rm cris}\), and using
Shapiro evaluation at the identity coset. The invariants
are the crystalline module over the unramified quadratic
field, viewed over \(\Q_p\), whose Frobenius cyclically
interchanges its two coefficient fibers. Hence its polynomial is \(T^2-1\),
as in \eqref{eq:pair-roots}.
All statements use actual crystalline operators and
actual coefficients, not a comparison of only their
semisimplifications at a bad place.

Now take the direct sum
\begin{equation}\label{eq:mother}
   V^{(0)}=
      \bigoplus_{j=1}^{m} U_0(D^{j-1})
      \ \oplus\
      \bigoplus_{i=1}^{k} U_i(1)
      \ \oplus\
      \bigoplus_{i=1}^{k}
                   \big(U_0(q_i)\otimes U_i(1)\big),
\end{equation}
with \(q_i\) the radix integers of Section 3.
This uses a common multiplication realization for the
powers of \(\chi_0\). The last block is an actual
four-dimensional tensor product of two orthogonal
pairs, with its orthogonal tensor-product form.
The direct sum is pure of weight zero and orthogonal.
Twist it by the single \(\Q_\ell(-R)\), with \(R>0\)
large enough that every Hodge--Tate weight becomes
nonnegative. The result \(V\) is a genuine actual
rational pure weight-\(2R\) system with perfect symmetric
pairing into \(\Q_\ell(-2R)\), and dimension
\[
             2m+2k+4k=2h+12k+6 .
\]
The weight \(2R\) is allowed to be large.
All unramified and actual crystalline comparisons follow
from the preceding pair comparisons and exact tensor
operations. The term geometric here concerns precisely
these finitely ramified de Rham pure systems with the
stipulated genuine good local comparisons.
The theory of CM motives gives an additional motivic
interpretation of algebraic Hecke characters
\cite[Thm.~2.3.13]{Patrikis}; we do not assert
a common Chow projector or a realization in a fixed
ordinary cohomological degree of a smooth projective
variety.

For clarity, the actual algebraic envelope has the
claimed structure, not just the prescribed abstract
weights. On restriction to \(G_N\), the normalized
characters \(\chi_i\) have independent labelled infinity
types. On the embeddings of \(N\) these types are,
up to initial signs, \(A\) times the distinct quadratic
sign functions on the cube \((C_2)^{k+1}\).
The constant Tate type is independent of them, by
character orthogonality. Thus no nonzero integer relation
among them can have finite image, since any finite
character has zero Hodge--Tate weights. The actual
connected envelope of their joint rank-one representation
on \(G_N\) is the full torus.
Outside \(G_N\) the independent quadratic symbols act by
the corresponding swaps of the basic pair weight lines.
Every symbol is detected by the basic \(U_0(1)\)
and \(U_i(1)\) present in \eqref{eq:mother}.
Thus the normalized joint group is the product of
the rank-one torus normalizers
\((\Gm\rtimes C_2)^{k+1}\),
represented in the indicated direct and tensor sums.
The common Tate twist amounts to including an independent
Tate torus and taking the faithful mother image,
a finite central quotient on the connected part:
a scalar in the kernel must multiply both weights of
each basic pair to one, forcing its Tate power and
each normalized character value to have finite order.
No swap of a basic pair is killed by a scalar.
The components remain the same sign cube.
Writing \(b,\alpha_i\) for the normalized \(\chi_0,\chi_i\)
directions, the pullback of the actual mother weights
is exactly \eqref{eq:weights} with \eqref{eq:radix}, after
the common Tate shift. The element called \(c_0\)
in Section 2 is global conjugation on the quadratic
cube; \(\delta_i\) flips precisely \(L_i\)'s symbol,
fixing \(L_0\) and all other symbols.
The finite quotient does not change the character equalities
or the actual normalized pair eigenvalue computations.

\section{Every good prime and the sharp certificate size}

We verify the character calculations at actual Frobenius
polynomials without passing to a generic good-prime subset.
Let \(p\) be unramified in all of the \(L_i\).
For each split \(L_i\), choose one prime \(P_i\) over \(p\)
and put \(X_i=\chi_i(P_i)\).
In the compositum of just the split quadratic fields,
\(p\) splits completely. If \(P_i^{h_0}=(a_i)\), the two
\(p\)-valuations in \(L_i\) of
\(X_i=(a_i/\bar a_i)^{w_0}\) are
\(+A\) and \(-A\), with \(A=h_0w_0\).
The primes of the split-fields compositum over \(p\)
realize all the independent sign choices. Hence
\[
        \prod_{i\ {\rm split}} X_i^{s_i}\in\mu_\infty
               \quad\Longrightarrow\quad
        \sum_{i\ {\rm split}} s_i\epsilon_i=0
                    \quad\text{for every sign vector }(\epsilon_i)_i,
\]
by taking these valuations and dividing by \(A\).
This forces \(s_i=0\) for all the split axes.
Thus the split-axis values are multiplicatively independent
modulo roots of unity at \emph{every} such prime.
The assertion uses independence of the chosen square classes,
not independence of arbitrary CM elliptic spectra.

At inert axes the pair matrix is conjugate to a pure swap,
so its two eigenvalues are \(1,-1\), as in
\eqref{eq:pair-roots}. The powers and tensors in
\eqref{eq:mother} use the same swap actions and the same
split-axis values. On each folded gamma block its two
scalar signs are indeed the ones used in Section 2:
when one factor swaps and the other remains split,
each of the other's weights is multiplied by both
signs. When both factors swap all four normalized
eigenvalues are two copies of each sign. A self block
of several such pairs uses their aggregate eigenvalue
multiplicities, not separate per-factor multiplicities.
In particular the alpha-folding block of \(r\) swaps
has self slot capacities \(2\lfloor r/2\rfloor\), and
the all-beta folding block contains at least \(m\) of each
sign.

It follows that normalized eigenvalue equality and
reciprocity are precisely equality and reciprocity of the
split-axis formal exponent vectors with their scalar
signs. A normalized product is torsion if and only if
its total split-axis exponent vector is zero.
There are no additional collisions caused by special
good primes. When the beta axis survives, reduction
modulo the radix and then iteration recover all the
formal beta coefficient equations, as in Section 3.
Thus the formal identity and singleton-flip balanced-rank
computations are exact at every prime of their respective
patterns, not just away from a density-zero exception.
The survival witnesses provided in the other sectors
are valid at every prime in those sectors too.
By the genuine crystalline comparison already proved
the same polynomials may be used at their own coefficient
characteristics.

For the Hodge eligibility filter in \eqref{eq:det},
purity forces \(t=Rd\). Each size \(n_i\)
is eligible: its identity balanced weight relation is
\(\gamma_i^+-\alpha_i-v_i\cdot\beta=0\);
evaluating its actual selected weights on the Hodge
cocharacter gives normalized Hodge sum zero. The common
Tate twist thus gives Hodge sum \(Rn_i\).
Rank two is always eligible by taking two
opposite Hodge entries from any reciprocal pair of
weight lines. This assertion concerns the Hodge multiset
only; the separate spectral capacity forbids selecting
both opposite roots when a reciprocal pair has
multiplicity one.

In fact all the raw ranks in \eqref{eq:singleton} also
pass the Hodge filter.
Each \(n_j+2\) is obtained by appending one unused spare
beta reciprocal pair to the Hodge selection for \(n_j\).
For \(i\ge2\) we have \(n_i-1=n_{i-1}+2\);
for \(i=1\) the integer \(n_1-1=h+4\) is even,
since \(k\ge2\). The latter is eligible by selection
of opposite Hodge pairs. These are Hodge-submultiset
choices, not extra spectral pairings.
Consequently the numerical signature-size sets after
filtering at every common good prime with identity or
singleton pattern are exactly \eqref{eq:identity} and
\eqref{eq:singleton}. In the other sectors we need
only the proven surviving \(n_i\)'s and rank two,
all of which are Hodge-eligible.

There is no additional common unramified good place at
a prime where some \(L_i\) ramifies: the corresponding
basic induced module has the nontrivial ramified
quadratic determinant before twisting, and the Tate twist
is unramified there at other coefficient primes.
Its nontrivial inertia is therefore present in the mother
direct sum. The entire common-good numerical pool of
this system is covered; no assertion is made about
using different kinds of test data at a bad prime.

We now prove the claimed minimum. For each \(i\),
the rank \(n_i\) survives at every good prime except
those of the singleton-flip pattern \(\delta_i\).
Therefore a finite certificate must include a prime of
each of those \(k\) different patterns.
But rank two survives at every nonidentity pattern,
so the certificate must also include an identity-pattern
prime. These \(k+1\) requirements are distinct.
Conversely take any one prime from each of the
\(k+1\) patterns. The identity-pattern survivors are
exactly the \(n_i\)'s, and the singleton-flip prime
for each \(i\) eliminates \(n_i\).
Their intersection is empty.
This proves the exact minimum \(k+1\).
Each required splitting pattern of \(N/\Q\) has
natural density \(2^{-k-1}\) by finite Chebotarev.
In particular primes of each required pattern do exist.
The density statement does not estimate the least prime
of a pattern. All places selected are permissible at all
coefficient comparisons, so the test itself can be used
without deleting the coefficient prime.
This completes the proof of Theorem~\ref{thm:main}.

\section{Example with three necessary places}

Take \(k=2\), so \(h=2\), \(m=11\) and dimension \(34\).
Use the two columns of
\(\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)\).
For example \(D=6\) satisfies the radix bound.
Choose \(L_0,L_1,L_2\) to be
\(\Q(\sqrt{-3}),\Q(\sqrt{-7}),\Q(\sqrt{-11})\).
Here \(n_1=7\) and \(n_2=10\).
Quadratic symbols at the following primes give the
indicated patterns in the order \(L_0,L_1,L_2\).
\[
\begin{array}{c|c|l}
 p&\text{pattern}&\text{raw balanced ranks}\\ \hline
 37&+++& 7,\ 10\\
 31&+-+& 2,\ 6,\ 10,\ 12\\
 43&++-& 2,\ 7,\ 9\\
 13&+--& \text{contains }2,\ 7,\ 10 .
\end{array}
\]
The first three rows are the exact raw balanced rank
sets from the identity and singleton tables.
They are also the actual Hodge-filtered rank sets:
\(7,10\) from the identity relations, the even ranks
by reciprocal Hodge pairs, and \(9=7+2\) by adding
an unused spare beta reciprocal pair to the Hodge
selection for \(7\).
The fourth row states only the surviving ranks needed
for the argument.
Thus \(37,31,43\) together give a certificate,
and no pair of good primes anywhere can give a
certificate for this system. The chosen primes are
illustrative, without any minimality claim for the
prime values.

\section{Scope}

Both the pairwise and the joint component determinant
tests in this paper are refinements of the numerical
isotropic-capacity criterion of the companion work
\cite{Connected,Components}.
The ordinary weak abelian part of a representation,
including the description via derived-zero weights in
B\"ockle--Hui \cite[Prop.~2.9, Cor.~2.10]{BH},
is a different, established theory; it does not
impose the reciprocal-capacity restriction on the
selected determinants. The Hadamard matrices, radix
encoding of bounded integer relations, algebraic Hecke
characters, induction, and rank-one crystalline comparison
are established tools. The contribution here is their
combination into the exact unbounded collection-size
obstruction with linear represented dimension and
genuinely rational common good-polynomial data.
The actual constructed systems are direct sums and
tensor products of semisimple dihedral systems,
with a Tate twist. Their semisimplicity already follows
from those constructions and reductivity of the represented
group. In particular, our examples do not show that any
actual obstruction to semisimplicity occurs, or that
a method other than this particular determinant test
needs many places.

\section*{Research direction and use of generative AI}
An Ju set the research direction and selected the problem area.
OpenAI's ChatGPT was used extensively for literature searches,
formulation of the results, proof development, drafting and revision.
The mathematical arguments and text were generated primarily by AI.
Separate AI-assisted checks do not constitute human peer review
or formal proof verification.

\end{document}